\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,longtable,listings}
\usepackage[margin=25mm]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{orcidlink}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\DeclareMathOperator{\ord}{ord}
\title{Stable trailing digits of Graham's number in arbitrary radices}
\author{Marco Rip\`a~\orcidlink{0000-0002-6036-5541}\\ [4pt]
\small Independent Researcher, Rome, Italy}
\date{}

\begin{document}
\maketitle
\begin{abstract}
\noindent By computing the exact $p$-adic valuations of differences between consecutive base-$3$ towers, we determine how many trailing digits Graham's number shares with every higher tower when expressed in radix $r$. For radices with a prime divisor other than $3$, we give an explicit height beyond which a floor formula yields the stable-digit count, from which we derive the least period of the congruence speed. A separate formula covers radices that are pure powers of $3$. Finally, we evaluate the exact count for every radix $2 \leq r \leq100$ and provide the Python program used to obtain these values.
\end{abstract}

\section{Introduction}
For integers $a\geq2$ and $b\geq0$, we follow \cite{RD26,R26} in writing ${}^{0}a=1$ and ${}^{b+1}a=a^{{}^{b}a}$. We use the integer super-logarithm of \cite[Definition 2.1]{R25} only for towers of base $3$, for which $\operatorname{slog}_3({}^{b}3)=b$.

In Knuth's up-arrow notation \cite{Knuth}, we define the Graham sequence $(g_k)_{k\geq1}$ recursively by
\begin{equation}\label{eq:graham}
g_1=3\uparrow\uparrow\uparrow\uparrow3,\qquad g_2=3\underbrace{\uparrow\cdots\uparrow}_{g_1\text{ arrows}}3,\qquad \ldots, \qquad g_k=3\uparrow^{g_{k-1}}3\quad(k\geq2),
\end{equation}
with $G:=g_{64}$ as in \cite[Equation (1.1)]{R25}.

From here on, for each integer $r\geq2$, we denote by $G_r$ the radix-$r$ representation of $G$. The tower height $\operatorname{slog}_3(G)$ is independent of $r$, and the problem is to determine exactly how many rightmost digits $G_r$ shares with every base-$3$ tower of strictly greater height. In the decimal case $r=10$, the exact count is $\operatorname{slog}_3(G)-1$ by \cite[Theorem 2.3]{R25}.

Blakley and Borosh established modular stabilization for power towers with a fixed base \mbox{\cite[Lemma~3.1]{BB83}}, and Shapiro and Shapiro treated towers with varying bases in \mbox{\cite[Corollary~2.11]{SS07}}. The author developed the theory of constant congruence speed independently of these results. In his $2011$ book \cite{R11}, he studied both the number of additional decimal digits that stabilize at each unit increase in tower height and the modular phase shifts of the rightmost non-stable digit. The former question led to the results of \cite{R20} and the explicit formula for the constant congruence speed in radix $10$ given in \cite{R21}. In the case of Graham's number, the phase shifts of base-$3$ towers yield a further conclusion: the $\operatorname{slog}_3(G)$-th digit from the right increases by $4$ modulo $10$ when we pass from $G$ to any higher base-$3$ tower \cite{R25}.

As usual, let $\mathbb Z$ denote the set of integers. For a prime $p$ and an integer $n\geq1$, we denote by $\nu_p(n)$ the largest nonnegative integer $j$ such that $p^j\mid n$. For each integer $b\geq0$, let $D_b:={}^{b+1}3-{}^b3$ denote the difference between consecutive towers.

Recalling the definitions in \cite[Equations (2.1)--(2.2)]{R26}, we write the stable-digit count and its increment, the congruence speed, as follows, where $j$ ranges over the nonnegative integers and $p$ over the prime divisors of $r$:
\begin{align}
 s_b^{[r]}(3)&:=\max\{j\geq0:{}^{b+1}3\equiv{}^b3\pmod{r^j}\}=\min_{p\mid r}\left\lfloor\frac{\nu_p(D_b)}{\nu_p(r)}\right\rfloor,\label{eq:sb}\\
 v_b^{[r]}(3)&:=s_b^{[r]}(3)-s_{b-1}^{[r]}(3),\quad b\geq1.\label{eq:vb}
\end{align}
Let us point out that a block of $j$ common trailing digits means congruence modulo $r^j$, with the usual zero padding in modular comparisons. Since the next tower is among those being compared, the number of digits common to $G_r$ and \emph{every} higher tower is at most $s_{\operatorname{slog}_3(G)}^{[r]}(3)$. We prove equality in Theorem~\ref{thm:main}.

For every prime $p\geq5$, let $\ord_p(3)$ be the multiplicative order of $3$ modulo $p$.
The constants giving the eventual increase in the corresponding valuations are defined by
\begin{equation}\label{eq:constants}
 c_2(3)=\nu_2(3^2-1)-1=2,\qquad c_p(3)=\nu_p(3^{\ord_p(3)}-1)=\nu_p(3^{p-1}-1)\quad(p\geq5).
\end{equation}
For every prime $p\geq5$, let $b_p$ be the first height at which $p\mid D_b$. By the recurrence in \eqref{eq:recurrence}, this is equivalent to setting
\begin{equation}\label{eq:activation}
 b_p:=\min\{b\in\mathbb Z:b\geq2,\ \ord_p(3)\mid D_{b-1}\}.
\end{equation}
Proposition~\ref{prop:local} proves that $b_p$ exists and gives the valuation in the form $c_p(3)\cdot(b-b_p+1)$ for $b\geq b_p$. To write this as $c_p(3)\cdot b+\gamma_p$, as in the proof of \cite[Theorem~3.3]{R26}, we set $\gamma_p:=c_p(3)\cdot(1-b_p)$. For $p=2$, the corresponding valuation is $2\cdot b+1$ for $b\geq1$, so $\gamma_2:=1$.

When $r$ has a prime divisor other than $3$, let $\lambda_r(3)$ denote the smallest slope among the contributions of such primes to \eqref{eq:sb}, and let $\beta_r(3)$ denote the smallest intercept among the contributions with that slope.

Letting $p$ range over the prime divisors of $r$ other than $3$ in both minima, we have
\begin{equation}\label{eq:lambda}
\lambda_r(3):=\min_p\frac{c_p(3)}{\nu_p(r)},\qquad
\beta_r(3):=\min\left\{\frac{\gamma_p}{\nu_p(r)}\,\middle|\,\frac{c_p(3)}{\nu_p(r)}=\lambda_r(3)\right\}.
\end{equation}
For $3\nmid r$, these are the slope and intercept in the lifting-the-exponent (LTE) formulas of \mbox{\cite[Theorem~3.3]{R26}}. If $3\mid r$ and $r$ has another prime divisor, Theorem~\ref{thm:floor} shows that the \mbox{$3$-adic} contribution can be omitted from \eqref{eq:sb} for $b\geq8\cdot r^4$. Lastly, if $r$ is a power of $3$, the index set in~\eqref{eq:lambda} is empty, so the $3$-adic valuation alone gives the count in Corollary~\ref{cor:allradices}.

\section{Exact \texorpdfstring{$p$}{p}-adic valuations}\label{sec:prime}
To obtain the exact formulas for $\nu_p(D_b)$, we study the recurrence for the differences between consecutive towers, using the following lemma when $p\geq5$ to show that $b_p$ exists and satisfies $b_p\leq\ord_p(3)+1$.
\begin{lemma}\label{lem:stabilization}
For all $m,b\in\mathbb Z$ with $1\leq m\leq b$, we have ${}^{b+1}3\equiv{}^{b}3\pmod{m}$.
\end{lemma}
\begin{proof}
We use strong induction on $m$, with $m=1$ immediate. Write $\varphi$ for Euler's totient function. Let $q$ be a prime divisor of $m$ and put $e=\nu_q(m)$. If $q=3$, both towers are divisible by $3^e$, since $\nu_3({}^{b}3)={}^{b-1}3\geq b\geq m\geq e$. If $q\ne3$, Euler's theorem reduces the desired congruence modulo $q^e$ to the congruence between the two exponents modulo $\varphi(q^e)$. Since $\varphi(q^e)<q^e\leq m$ and $b-1\geq\varphi(q^e)$, the induction hypothesis applies. The Chinese remainder theorem finishes the proof. This gives an explicit sufficient height in the setting of the stabilization argument in \cite[Lemma 3.1]{R26}.
\end{proof}

\begin{proposition}\label{prop:local}
Let $p$ be a prime number. For every integer $b\geq1$, we have
\begin{equation}\label{eq:local}
\nu_p({}^{b+1}3-{}^b3)=
\begin{cases}
2\cdot b+1 & \textnormal{if } p=2\\
{}^{b-1}3 & \textnormal{if } p=3\\
c_p(3)\cdot\max\{0,b-b_p+1\} & \textnormal{if } p\geq5
\end{cases}\quad.
\end{equation}
Moreover, if $p\geq5$, then $2\leq b_p\leq\ord_p(3)+1\leq p$.
\end{proposition}
\begin{proof}
Direct calculation gives $D_0=2$, $D_1=24$, and
\begin{equation}\label{eq:recurrence}
D_b=3^{{}^{b-1}3}\cdot\bigl(3^{D_{b-1}}-1\bigr)\qquad(b\geq1).
\end{equation}
We prove $D_{b-1}\mid D_b$ for every $b\geq1$ by induction, starting with $D_0 \mid D_1$ (i.e., $2 \mid 24$).
For $b\geq2$, assume that $D_{b-2}\mid D_{b-1}$. Then $3^{D_{b-2}}-1\mid3^{D_{b-1}}-1$, while $3^{{}^{b-2}3}\mid3^{{}^{b-1}3}$, so comparing the two factorizations in \eqref{eq:recurrence} gives $D_{b-1}\mid D_b$.
Every $D_b$ is even, so the $2$-adic lifting-the-exponent formula gives $\nu_2(D_b)=\nu_2(D_{b-1})+2$, with initial value $\nu_2(D_0)=1$.
For $p=3$, the factor $3^{D_{b-1}}-1$ is coprime to $3$, and therefore \eqref{eq:recurrence} gives $\nu_3(D_b)={}^{b-1}3$.
Now, let $p\geq5$ be prime. We have $p\nmid D_1=24$, and for every $b\geq1$ it follows from \eqref{eq:recurrence} that $p\mid D_b$ exactly when $\ord_p(3)\mid D_{b-1}$. Lemma~\ref{lem:stabilization} applied to $m=\ord_p(3)$ ensures that this condition holds for $b\geq\ord_p(3)+1$, so $b_p$ exists and satisfies $2\leq b_p\leq\ord_p(3)+1\leq p$. As $D_{b-1}\mid D_b$, the condition persists from $b=b_p$ onward. For $1\leq b<b_p$, we thus have $\nu_p(D_b)=0$, while for $b\geq b_p$ we can write $3^{D_{b-1}}=(3^{\ord_p(3)})^{D_{b-1}/\ord_p(3)}$ and apply the odd-prime LTE formula to obtain $\nu_p(D_b)=c_p(3)+\nu_p\!\left(\frac{D_{b-1}}{\ord_p(3)}\right)=c_p(3)+\nu_p(D_{b-1})$, where the last equality holds since $\ord_p(3)\mid p-1$. Starting with $\nu_p(D_{b_p-1})=0$, this recurrence gives the third case of \eqref{eq:local}.
\end{proof}

\begin{corollary}\label{cor:allradices}
For all positive integers $e$ and $b$, we have
\begin{equation}\label{eq:pure3}
s_b^{[3^e]}(3)=\left\lfloor\frac{{}^{b-1}3}{e}\right\rfloor.
\end{equation}
Consequently, for each fixed $e$, the radix-$3^e$ congruence speed $v_b^{[3^e]}(3)$ of $3$ tends to infinity as $b\to\infty$ and hence is not eventually periodic.
\end{corollary}
\begin{proof}
When $r=3^e$, the minimum in \eqref{eq:sb} contains only the term for $p=3$, with $\nu_3(r)=e$, so the second case of \eqref{eq:local} gives \eqref{eq:pure3}. For $b\geq2$, taking consecutive differences in \eqref{eq:pure3} gives $v_b^{[3^e]}(3)\geq({}^{b-1}3-{}^{b-2}3)/e-1$, whose right-hand side tends to infinity for fixed $e$.
\end{proof}

\section{Stable trailing digits of Graham's number}\label{sec:main}
For every radix $r$ with a prime divisor other than $3$, we first determine the value of the minimum in \eqref{eq:sb} at sufficiently large tower heights; we then apply the resulting formula at height $\operatorname{slog}_3(G)$, using Corollary~\ref{cor:allradices} when $r$ is a power of $3$.
\begin{theorem}\label{thm:floor}
Let $r\geq2$ be an integer with a prime divisor other than $3$, and let $p$ range over the primes satisfying $p\mid r$ and $p\ne3$. Then, for every integer $b\geq8\cdot r^4$, we have
\begin{equation}\label{eq:floor}
s_b^{[r]}(3)=\min_p\left\lfloor\frac{c_p(3)\cdot b+\gamma_p}{\nu_p(r)}\right\rfloor=\left\lfloor b\cdot\lambda_r(3)+\beta_r(3)\right\rfloor.
\end{equation}
Moreover, if we write $\lambda_r(3)=u/d$ in lowest terms, with $u$ and $d$ positive integers, then the sequence of increments $v_b^{[r]}(3)$ is periodic for $b\geq8\cdot r^4+1$, with least period $d$. It is constant and equal to $u$ if $d=1$, while for $d>1$ it takes the two values $\lfloor u/d\rfloor$ and $\lceil u/d\rceil$ (the latter exactly $u-d\cdot\lfloor u/d\rfloor$ times per period).
\end{theorem}
\begin{proof}
For each prime $p\geq5$ dividing $r$, Proposition~\ref{prop:local} gives $\nu_p(D_b)=c_p(3)\cdot b+\gamma_p$ for every $b\geq r$, since $b_p\leq p\leq r$. For $p=2$, the same formula holds for every $b\geq1$ by \eqref{eq:local}, with $c_2(3)=2$ and $\gamma_2=1$. For $p\geq5$, we have $p^{c_p(3)}\leq3^{p-1}-1<p^{p-1}$ by \eqref{eq:constants}, and hence $c_p(3)<p-1$. Together with $\gamma_p=c_p(3)\cdot(1-b_p)$ for $p\geq5$, these bounds give $0<c_p(3)\leq2\cdot r$ and $-2\cdot r^2\leq\gamma_p\leq1$ for every prime $p\ne3$ dividing $r$.
The intercepts $\gamma_p/\nu_p(r)$ therefore lie in $[-2\cdot r^2,1]$, while any two distinct slopes $c_p(3)/\nu_p(r)$ differ by at least $1/r^2$ because their denominators do not exceed $r$. For $b\geq8\cdot r^4$, we have $b/r^2>2\cdot r^2+1$, so every term with slope $\lambda_r(3)$ is smaller, before taking floors, than every term with a larger slope. Among the terms with slope $\lambda_r(3)$, the minimum is attained at the smallest intercept $\beta_r(3)$. Taking floors now gives \eqref{eq:floor} when $3\nmid r$.
If $3\mid r$, the term corresponding to $p=3$ in \eqref{eq:sb} is ${}^{b-1}3/\nu_3(r)$ before taking the floor, whereas each competing term is at most $2\cdot r\cdot b+1$. For $b\geq8\cdot r^4$, we have ${}^{b-1}3\geq3^{b-1}\geq b^2$ and $b^2/r>2\cdot r\cdot b+1$. As $\nu_3(r)\leq r$, the term for $p=3$ is strictly larger than each competing term before taking floors. Taking floors preserves the weak inequality, so omitting the term for $p=3$ leaves the minimum unchanged and proves \eqref{eq:floor} also in this case.
For $b\geq8\cdot r^4+1$, we can apply \eqref{eq:floor} at both $b$ and $b-1$. Increasing the height by $d$ adds $u$ to the argument of each floor, so their difference $v_b^{[r]}(3)$ has period $d$, and summing over any $d$ consecutive heights gives $u$ by telescoping. If $d=1$, every increment equals $u$, while for $d>1$ each increment is either $\lfloor u/d\rfloor$ or $\lceil u/d\rceil$. These two integers differ by $1$, so the larger occurs exactly $u-d\cdot\lfloor u/d\rfloor$ times per period. Finally, let $D$ be a positive integer such that $v_{b+D}^{[r]}(3)=v_b^{[r]}(3)$ for all sufficiently large $b$. For such $b$, the sum of the $d\cdot D$ consecutive increments starting at height $b$ equals $D\cdot u$ by periodicity with period $d$, while periodicity with period $D$ makes the same sum divisible by $d$. Thus $d\mid D\cdot u$, and the coprimality of $u$ and $d$ gives $d\mid D$, proving that $d$ is the least period. This agrees with the least-period argument in \mbox{\cite[Theorem~3.3]{R26}}.
\end{proof}

\begin{lemma}\label{lem:grahamheight}
The integer $\operatorname{slog}_3(G)$ is a base-$3$ tower of height greater than $100$. In particular,
\begin{equation}\label{eq:heightbound}
\operatorname{slog}_3(G)>8\cdot100^4+1,
\end{equation}
and for every integer $m$ with $1\leq m\leq100$,
\begin{equation}\label{eq:heightmod}
\operatorname{slog}_3(G)\equiv{}^{m}3\pmod{m}.
\end{equation}
\end{lemma}
\begin{proof}
Expanding the iterated base-$3$ hexation for $G$ given in \mbox{\cite[p.~608]{R25}}, we can write $G=3\uparrow\uparrow\uparrow n$ for an integer $n\geq4$. Consequently, $\operatorname{slog}_3(G)=3\uparrow\uparrow\uparrow(n-1)={}^{h}3$, where $h:=3\uparrow\uparrow\uparrow(n-2)\geq{}^{3}3>100$, so \eqref{eq:heightbound} follows immediately. For $1\leq m\leq100$, Lemma~\ref{lem:stabilization} gives ${}^{h}3\equiv{}^{m}3\pmod{m}$ by successive congruences from height $m$ to height $h$, proving \eqref{eq:heightmod}.
\end{proof}

\begin{theorem}\label{thm:main}
For every integer $r\geq2$, the number of trailing radix-$r$ digits shared by $G_r$ and \emph{every} higher base-$3$ tetration is exactly
\begin{equation}\label{eq:generalexact}
s_{\operatorname{slog}_3(G)}^{[r]}(3).
\end{equation}
If $r$ is a power of $3$ or $8\cdot r^4\leq\operatorname{slog}_3(G)$, then, with $e$ ranging over the positive integers, we have
\begin{equation}\label{eq:main}
s_{\operatorname{slog}_3(G)}^{[r]}(3)=
\begin{cases}
\displaystyle\left\lfloor\frac{{}^{\operatorname{slog}_3(G)-1}3}{e}\right\rfloor & \textnormal{if } r=3^e\\
\displaystyle\left\lfloor\operatorname{slog}_3(G)\cdot\lambda_r(3)+\beta_r(3)\right\rfloor & \textnormal{otherwise}
\end{cases}\quad.
\end{equation}
\end{theorem}
\begin{proof}
For all $b,c\in\mathbb Z$ with $b\geq0$ and $c\geq1$, the divisibility $D_b\mid D_{b+1}$ proved in Proposition~\ref{prop:local} gives $D_b\mid{}^{b+c}3-{}^b3$ by telescoping the consecutive differences. Therefore, for every integer $j\geq0$, if ${}^{b}3\equiv{}^{b+1}3\pmod{r^j}$, then ${}^{b}3\equiv{}^{b+c}3\pmod{r^j}$ for every integer $c\geq1$. Conversely, for $c=1$, we have ${}^{b}3\not\equiv{}^{b+1}3\pmod{r^{s_b^{[r]}(3)+1}}$ by the definition of $s_b^{[r]}(3)$, so setting $b=\operatorname{slog}_3(G)$ gives \eqref{eq:generalexact} for every radix. Its value is determined by \eqref{eq:sb} and Proposition~\ref{prop:local}. Corollary~\ref{cor:allradices} covers the case where $r$ is a power of $3$. If $r$ has a prime divisor other than $3$ and $8\cdot r^4\leq\operatorname{slog}_3(G)$, taking $b=\operatorname{slog}_3(G)$ in Theorem~\ref{thm:floor} gives the second case of \eqref{eq:main}.
\end{proof}
It follows from \eqref{eq:heightbound} that \eqref{eq:main} holds for every radix $2\leq r\leq100$. For each such $r$ with a prime divisor other than $3$, let $d$ denote the least period in Theorem~\ref{thm:floor}, so that $d$ is the denominator of $\lambda_r(3)$ in lowest terms. If $p$ attains the minimum defining $\lambda_r(3)$ in \eqref{eq:lambda}, then $\lambda_r(3)=c_p(3)/\nu_p(r)$, so $d\mid\nu_p(r)$ and hence $d\leq6$ (since $2^7>100$). Taking $m=d$ in \eqref{eq:heightmod} gives the residue of $\operatorname{slog}_3(G)$ modulo $d$ needed to simplify the floor in \eqref{eq:main}. The offsets $\gamma_p$ already account for the preperiod, so the formulas in Table~\ref{tab:results} can be obtained without iterating up to the threshold $8\cdot r^4$.

\section{Exact results for each radix \texorpdfstring{$r=2,3,\ldots,100$}{2 through 100}}
Let $k$ and $d$ be positive integers. In Table~\ref{tab:results}, ``constant $k$'' means that the congruence speed is eventually constant and equal to $k$, ``period $d$'' gives its least eventual period when $d>1$, and ``nonperiodic'' indicates that the congruence speed tends to infinity. Among these radices, $68$ have eventual constant congruence speed $1$, $9$ have eventual constant congruence speed $2$, and $18$ have a nonconstant, eventually periodic congruence speed. The remaining $4$ are powers of $3$.

\begingroup\small
\setlength{\LTleft}{\fill}
\setlength{\LTright}{\fill}
\setlength{\LTcapwidth}{\linewidth}
\begin{longtable}{|c|c|c|}
\hline
$r$ & Eventual congruence speed & Exact number of stable trailing digits\\
\hline
\endfirsthead
\hline
$r$ & Eventual congruence speed & Exact number of stable trailing digits\\
\hline
\endhead
\hline
\endfoot
\endlastfoot
$2$ & constant $2$ & $2\cdot\operatorname{slog}_3(G)+1$ \\
$3$ & nonperiodic & ${}^{\operatorname{slog}_3(G)-1}3$ \\
$4$ & constant $1$ & $\operatorname{slog}_3(G)$ \\
$5$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$6$ & constant $2$ & $2\cdot\operatorname{slog}_3(G)+1$ \\
$7$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$8$ & period $3$ & $\frac{2\cdot\operatorname{slog}_3(G)}{3}$ \\
$9$ & nonperiodic & $\frac{{}^{\operatorname{slog}_3(G)-1}3-1}{2}$ \\
$10$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$11$ & constant $2$ & $2\cdot\operatorname{slog}_3(G)-4$ \\
$12$ & constant $1$ & $\operatorname{slog}_3(G)$ \\
$13$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$14$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$15$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$16$ & period $2$ & $\frac{\operatorname{slog}_3(G)-1}{2}$ \\
$17$ & constant $1$ & $\operatorname{slog}_3(G)-2$ \\
$18$ & constant $2$ & $2\cdot\operatorname{slog}_3(G)+1$ \\
$19$ & constant $1$ & $\operatorname{slog}_3(G)-2$ \\
$20$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$21$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$22$ & constant $2$ & $2\cdot\operatorname{slog}_3(G)-4$ \\
$23$ & constant $1$ & $\operatorname{slog}_3(G)-3$ \\
$24$ & period $3$ & $\frac{2\cdot\operatorname{slog}_3(G)}{3}$ \\
$25$ & period $2$ & $\frac{\operatorname{slog}_3(G)-1}{2}$ \\
$26$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$27$ & nonperiodic & $\frac{{}^{\operatorname{slog}_3(G)-1}3}{3}$ \\
$28$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$29$ & constant $1$ & $\operatorname{slog}_3(G)-2$ \\
$30$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$31$ & constant $1$ & $\operatorname{slog}_3(G)-2$ \\
$32$ & period $5$ & $\frac{2\cdot\operatorname{slog}_3(G)+1}{5}$ \\
$33$ & constant $2$ & $2\cdot\operatorname{slog}_3(G)-4$ \\
$34$ & constant $1$ & $\operatorname{slog}_3(G)-2$ \\
$35$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$36$ & constant $1$ & $\operatorname{slog}_3(G)$ \\
$37$ & constant $1$ & $\operatorname{slog}_3(G)-2$ \\
$38$ & constant $1$ & $\operatorname{slog}_3(G)-2$ \\
$39$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$40$ & period $3$ & $\frac{2\cdot\operatorname{slog}_3(G)}{3}$ \\
$41$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$42$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$43$ & constant $1$ & $\operatorname{slog}_3(G)-2$ \\
$44$ & constant $1$ & $\operatorname{slog}_3(G)$ \\
$45$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$46$ & constant $1$ & $\operatorname{slog}_3(G)-3$ \\
$47$ & constant $1$ & $\operatorname{slog}_3(G)-4$ \\
$48$ & period $2$ & $\frac{\operatorname{slog}_3(G)-1}{2}$ \\
$49$ & period $2$ & $\frac{\operatorname{slog}_3(G)-1}{2}$ \\
$50$ & period $2$ & $\frac{\operatorname{slog}_3(G)-1}{2}$ \\
$51$ & constant $1$ & $\operatorname{slog}_3(G)-2$ \\
$52$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$53$ & constant $1$ & $\operatorname{slog}_3(G)-2$ \\
$54$ & constant $2$ & $2\cdot\operatorname{slog}_3(G)+1$ \\
$55$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$56$ & period $3$ & $\frac{2\cdot\operatorname{slog}_3(G)}{3}$ \\
$57$ & constant $1$ & $\operatorname{slog}_3(G)-2$ \\
$58$ & constant $1$ & $\operatorname{slog}_3(G)-2$ \\
$59$ & constant $1$ & $\operatorname{slog}_3(G)-3$ \\
$60$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$61$ & constant $1$ & $\operatorname{slog}_3(G)-2$ \\
$62$ & constant $1$ & $\operatorname{slog}_3(G)-2$ \\
$63$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$64$ & period $3$ & $\frac{\operatorname{slog}_3(G)}{3}$ \\
$65$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$66$ & constant $2$ & $2\cdot\operatorname{slog}_3(G)-4$ \\
$67$ & constant $1$ & $\operatorname{slog}_3(G)-3$ \\
$68$ & constant $1$ & $\operatorname{slog}_3(G)-2$ \\
$69$ & constant $1$ & $\operatorname{slog}_3(G)-3$ \\
$70$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$71$ & constant $1$ & $\operatorname{slog}_3(G)-2$ \\
$72$ & period $3$ & $\frac{2\cdot\operatorname{slog}_3(G)}{3}$ \\
$73$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$74$ & constant $1$ & $\operatorname{slog}_3(G)-2$ \\
$75$ & period $2$ & $\frac{\operatorname{slog}_3(G)-1}{2}$ \\
$76$ & constant $1$ & $\operatorname{slog}_3(G)-2$ \\
$77$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$78$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$79$ & constant $1$ & $\operatorname{slog}_3(G)-2$ \\
$80$ & period $2$ & $\frac{\operatorname{slog}_3(G)-1}{2}$ \\
$81$ & nonperiodic & $\frac{{}^{\operatorname{slog}_3(G)-1}3-3}{4}$ \\
$82$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$83$ & constant $1$ & $\operatorname{slog}_3(G)-2$ \\
$84$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$85$ & constant $1$ & $\operatorname{slog}_3(G)-2$ \\
$86$ & constant $1$ & $\operatorname{slog}_3(G)-2$ \\
$87$ & constant $1$ & $\operatorname{slog}_3(G)-2$ \\
$88$ & period $3$ & $\frac{2\cdot\operatorname{slog}_3(G)}{3}$ \\
$89$ & constant $1$ & $\operatorname{slog}_3(G)-3$ \\
$90$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$91$ & constant $1$ & $\operatorname{slog}_3(G)-1$ \\
$92$ & constant $1$ & $\operatorname{slog}_3(G)-3$ \\
$93$ & constant $1$ & $\operatorname{slog}_3(G)-2$ \\
$94$ & constant $1$ & $\operatorname{slog}_3(G)-4$ \\
$95$ & constant $1$ & $\operatorname{slog}_3(G)-2$ \\
$96$ & period $5$ & $\frac{2\cdot\operatorname{slog}_3(G)+1}{5}$ \\
$97$ & constant $1$ & $\operatorname{slog}_3(G)-2$ \\
$98$ & period $2$ & $\frac{\operatorname{slog}_3(G)-1}{2}$ \\
$99$ & constant $2$ & $2\cdot\operatorname{slog}_3(G)-4$ \\
$100$ & period $2$ & $\frac{\operatorname{slog}_3(G)-1}{2}$ \\
\hline
\noalign{\vskip 6pt}
\caption{Exact stable trailing-digit counts of Graham's number in radices $r=2,\ldots,100$.}\label{tab:results}\\
\end{longtable}
\endgroup

For example, let us consider the entry for $r=10$ in Table~\ref{tab:results} (i.e., $s_{\operatorname{slog}_3(G)}^{[10]}(3)=\operatorname{slog}_3(G)-1$). Since $c_5(3)=1$ and $b_5=2$, we have $\nu_5(D_b)=b-1$ for every $b\geq2$, while $\nu_2(D_b)=2\cdot b+1$, so $s_b^{[10]}(3)=b-1$ throughout this range. In particular, setting $b=\operatorname{slog}_3(G)$ recovers the decimal result of \mbox{\cite[Theorem~2.3]{R25}}. In radix $8$, we have $s_b^{[8]}(3)=\lfloor(2\cdot b+1)/3\rfloor$ and the congruence speed has least period $3$. Taking $m=3$ in \eqref{eq:heightmod} gives $\operatorname{slog}_3(G)\equiv0\pmod{3}$, so $s_{\operatorname{slog}_3(G)}^{[8]}(3)=2\cdot\operatorname{slog}_3(G)/3$. In radix $9$, the numerator in \eqref{eq:pure3} is odd, so setting $e=2$ and $b=\operatorname{slog}_3(G)$ gives $({}^{\operatorname{slog}_3(G)-1}3-1)/2$.

\paragraph{Use of artificial intelligence.} The derivations, proofs, and Python implementation were prepared with assistance from an OpenAI language model under the author's direction. The author has critically reviewed the mathematical arguments, computations, and final manuscript, and assumes full responsibility for its scientific contents.

\appendix
\section*{Appendix}
The following Python~3 program uses only the standard library. It checks the $p$-adic valuation formulas at small tower heights and writes the $99$ rows of Table~\ref{tab:results} to \texttt{graham\_rows.tex} in the same directory as the script, using modular exponentiation and exact rational arithmetic without constructing $G$.

\begin{lstlisting}
from fractions import Fraction
from functools import lru_cache
from math import floor
from pathlib import Path
@lru_cache(None)
def factor(n):
    result, p = [], 2
    while p * p <= n:
        e = 0
        while n % p == 0:
            n //= p
            e += 1
        if e:
            result.append((p, e))
        p = 3 if p == 2 else p + 2
    if n > 1:
        result.append((n, 1))
    return tuple(result)
@lru_cache(None)
def phi(n):
    result = n
    for p, _ in factor(n):
        result = result // p * (p - 1)
    return result
@lru_cache(None)
def tower_cap(b, limit):
    if limit <= 1 or b == 0:
        return min(1, limit)
    count, power = 0, 1
    while power < limit:
        power *= 3
        count += 1
    exponent = tower_cap(b - 1, count)
    return limit if exponent == count else 3 ** exponent
@lru_cache(None)
def tower_mod(b, n):
    if n == 1:
        return 0
    if b == 0:
        return 1
    b = min(b, n)
    totient = phi(n)
    exponent = tower_mod(b - 1, totient)
    if n % 3 == 0 and tower_cap(b - 1, totient) == totient:
        exponent += totient
    return pow(3, exponent, n)
@lru_cache(None)
def prime_data(p):
    if p == 2:
        return 2, 1
    order = p - 1
    for q, _ in factor(order):
        while order % q == 0 and pow(3, order // q, p) == 1:
            order //= q
    c, modulus = 0, p
    while pow(3, order, modulus) == 1:
        c += 1
        modulus *= p
    for b in range(2, p + 1):
        if tower_mod(b, order) == tower_mod(b - 1, order):
            return c, c * (1 - b)
    raise AssertionError('Activation bound failed')
def row(r):
    h = r'\operatorname{slog}_3(G)'
    entries = []
    for p, e in factor(r):
        if p != 3:
            c, gamma = prime_data(p)
            entries.append((Fraction(c, e), Fraction(gamma, e)))
    if entries:
        slope, beta = min(entries)
        u, d = slope.numerator, slope.denominator
        residue = tower_mod(d, d)
        offset = d * floor(slope * residue + beta) - u * residue
        numerator = h if u == 1 else rf'{u}\cdot' + h
        behavior = f'constant {u}' if d == 1 else f'period {d}'
    else:
        _, d = factor(r)[0]
        numerator = '{}^{' + h + '-1}3'
        offset = -tower_mod(d, d)
        behavior = 'nonperiodic'
    if offset:
        numerator += f'{offset:+d}'
    formula = numerator if d == 1 else rf'\frac{{{numerator}}}{{{d}}}'
    return behavior, formula
def verify():
    towers = (1, 3, 27, pow(3, 27))
    for r in range(2, 101):
        for b in range(4):
            assert tower_mod(b, r) == towers[b] % r
        for b in (1, 2, 3):
            valuations = []
            for p, e in factor(r):
                if p == 3:
                    val = towers[b - 1]
                else:
                    c, gamma = prime_data(p)
                    val = max(0, c * b + gamma)
                valuations.append(val // e)
            predicted = min(valuations)
            modulus = r ** (predicted + 1)
            difference = (pow(3, towers[b], modulus) - towers[b]) % modulus
            assert difference % (r ** predicted) == 0 and difference != 0, (r, b)
    for p in range(2, 101):
        if p == 3 or factor(p) != ((p, 1),):
            continue
        c, gamma = prime_data(p)
        for b in range(1, 8):
            v = max(0, c * b + gamma)
            modulus = p ** (v + 1)
            difference = (tower_mod(b + 1, modulus)
                          - tower_mod(b, modulus)) % modulus
            assert difference % (p ** v) == 0, (p, b)
            assert difference != 0, (p, b)
    h = r'\operatorname{slog}_3(G)'
    assert row(10) == ('constant 1', h + '-1')
    assert row(8) == ('period 3', r'\frac{2\cdot' + h + '}{3}')
    assert row(16) == ('period 2', r'\frac{' + h + '-1}{2}')
    print('All small-height, indexing, and decimal checks passed.')
def main():
    verify()
    lines = []
    for r in range(2, 101):
        behavior, formula = row(r)
        label, _, value = behavior.partition(' ')
        if value:
            label += f' ${value}$'
        lines.append(rf'${r}$ & {label} & ${formula}$ \\')
    target = Path(__file__).resolve().parent / 'graham_rows.tex'
    target.write_text('\n'.join(lines) + '\n', encoding='utf-8')
    print('Generated', len(lines), 'exact rows in', target)
if __name__ == '__main__':
    main()
\end{lstlisting}

\end{document}